\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Relaxations of Bernstein-Walsh Matroids and Excluded Minors for SOS-Rayleigh Weightings},pdfauthor={Junho Yeo},pdfsubject={Excluded minors, sums of squares and approximation by nonnegative matchings circuits}}

\newtheorem{theorem}{Theorem}
\newtheorem{principal}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\adm}{\mathcal S}
\newcommand{\K}{\mathcal K}
\newcommand{\Nw}{\operatorname{Newt}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\V}{\mathcal V}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\F}{\mathcal F}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\clink}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\dlink}[2]{\href{https://doi.org/#1}{#2}}

\begin{document}

\title[Relaxations and excluded minors]{Relaxations of Bernstein--Walsh Matroids\\ and Excluded Minors for SOS-Rayleigh Weightings}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{22 December 2026}
\thanks{Preprint. Copyright 2026 Junho Yeo. Article:
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code: \href{https://opensource.org/license/mit}{MIT}}

\begin{abstract}
We classify the representable circuit-hyperplane relaxations in
Conjecture~14 of Bernstein and Walsh and give a quantitative negative
answer to Ercan's Question~6.1.

When $K(r,t)$ has both rank and corank at least five, every
single relaxation is representable over every infinite field, and every
proper minor of $K(r,t)$ is representable over the rationals. The conjecture fails in
rank four, where a relaxation is nonrepresentable over every field
precisely when it has a V\'amos restriction. In corank four the same
criterion applies to the dual. We extend the classification to any two
omissions from the full cyclic list of forbidden sets.

For every positive weighting of the bases of $K(r,t)$, the Rayleigh
difference at the two central elements is not a sum of squares. For each
fixed $r\ge5$, we thus obtain arbitrarily large rank-$r$ excluded minors
for the class of matroids admitting a positive SOS-Rayleigh weighting.
These examples satisfy Ingleton's inequality and, in even rank, have the
weak half-plane property.

The same exchange argument shows that the infimum total variation
distance from the uniform V\'amos basis law to laws of nonnegative
matchings circuits exceeds $1/208$. For independent copies of the target,
the optimal error tends to one exponentially fast.
\end{abstract}
\maketitle

\section{Introduction}

The Bernstein--Walsh matroids are defined by a cyclic list of forbidden
sets with one set omitted. What changes if a second set is omitted?
We show that, away from rank and corank four, this single change makes
the matroid representable over every infinite field. Every proper minor of the original matroid then admits a representation
over $\Q$.

The obstruction in the original matroid persists when one passes from
linear representations to positive weights on bases. A sum-of-squares
identity would assign vectors to successive intervals of the cycle.
The forbidden sets force consecutive vectors to coincide, but the
omitted set forces the two end vectors to differ. Alternating paths in
matchings circuits give another realization of these vectors. In this
setting one can bound the effect of small nonzero coefficients, leading
to a quantitative answer to Ercan's approximation question.

\subsection{The Bernstein--Walsh family}
Use the indexing of \cite[Definition~10]{bw}. Let $t\ge3$ and
$4\le r\le 2t-2$. Take a rim $U=[2t]$, cyclically ordered, and two
centers $X=\{i,j\}=\{2t+1,2t+2\}$. For $1\le s\le t$ put
\begin{equation}\label{eq:bw}
 C_s=\{2s-1,2s,\ldots,2s+r-4\},\qquad
 A_s=X\cup C_s,\qquad B_s=C_s\cup C_{s+1},
\end{equation}
where rim indices are read modulo $2t$ and subscripts modulo $t$.
Thus $C_s$ has length $r-2$. The nonbases of size $r$ in $K(r,t)$ are
exactly
\begin{equation}\label{eq:bad}
                    A_1,\ldots,A_t,\quad B_1,\ldots,B_{t-1}.
\end{equation}
In particular $B_t$ is a basis. These matroids are sparse paving: each
$r$-set is a basis or a circuit-hyperplane. To \emph{relax} a
circuit-hyperplane is to add it to the list of bases, leaving the
ground set and every other basis unchanged.

Bernstein and Walsh proved the sparse paving property and
nonrepresentability over every field \cite[Proposition~11 and
Theorem~12]{bw}. They also proved Ingleton's inequality for
$5\le r\le 2t-3$ \cite[Proposition~13]{bw}. In that range the antichain
assertion of \cite[Proposition~15]{bw} follows independently from
Theorem~\ref{main:rank} below: every proper minor is rationally
representable, whereas no member is.

\begin{principal}[Single relaxations]\label{main:relax}
For $5\le r\le 2t-3$, relaxing any one member of \eqref{eq:bad} in
$K(r,t)$ gives a matroid representable over every infinite field.
For the two boundary ranks the same conclusion holds exactly in the
cases indicated below. In every remaining case the relaxation is
nonrepresentable over any field.
\[
\begin{array}{c|cc}
 &\text{relax } A_s&\text{relax } B_s\\ \hline
 r=4 & \max(s-1,t-s)\le2 & \max(s,t-s)\le2\\
 r=2t-2,\ t\ge4 & \max(s-1,t-s)\le2 & \max(s-1,t-1-s)\le2
\end{array}
\]
Here $1\le s\le t$ for $A_s$ and $1\le s<t$ for $B_s$.
\end{principal}

For example, in $K(4,4)$ relax $A_4=\{7,8,9,10\}$. On
$X\cup C_1\cup C_2\cup C_3$ the five nonbases are still
$A_1,A_2,A_3,B_1,B_2$. This restriction is $K(4,3)$, the V\'amos
matroid. Thus Conjecture~14 as printed on page~9 of \cite{bw} is false.
Proposition~15 of \cite{bw} as printed also allows rank four, where it
fails: deleting the final rim pair from $K(4,5)$ gives $K(4,4)$.

This counterexample is a direct consequence of the known V\'amos
obstruction. In fact the whole rank-four family occurs earlier: after
moving the central pair to the first two positions, $K(4,t)$ is the
matroid $V_{2t+2}$ of Burton, Vinzant and Youm
\cite[Definition~9 and Proposition~10]{bvy}. The positive result below
uses a construction for arbitrary rank and for two arbitrary omissions,
not just those in which $B_t$ is omitted.

\subsection{An obstruction for every positive weighting}
For a finite set $E$ and $f:2^E\to\R_{\ge0}$, write
\[
 P_f(z)=\sum_{S\subseteq E}f(S)z^S,\qquad z^S=\prod_{e\in S}z_e,
 \qquad \Delta_{ij}P=\partial_iP\,\partial_jP-P\,\partial_i\partial_jP.
\]
A multiaffine polynomial $P$ is \emph{SOS-Rayleigh} if each
$\Delta_{ij}P$, $i\ne j$, is a sum of squares of real polynomials. Write
$M\in\adm$ if such a $P_f$ exists with $f(S)>0$ precisely on the bases
of $M$. The weights are free to vary. In particular, failure of the
test for the ordinary basis polynomial does not settle membership.

\begin{principal}[Excluded minors]\label{main:rank}
For every $t\ge3$ and $4\le r\le 2t-2$, and every positive weighting
of the bases of $K(r,t)$, the single Rayleigh difference $\Delta_{ij}P_f$
at the two centers is not a sum of squares. For $5\le r\le2t-3$,
every proper minor is representable over $\Q$. Hence for every fixed
rank $r\ge5$ there are excluded minors for $\adm$ of unbounded size.
\end{principal}

There are many known excluded minors for real representability
\cite{mnr}. By Lemma~\ref{lem:det}, real representability implies
membership in $\adm$. This implication alone gives no obstruction to
membership for a nonrepresentable matroid. To prove that a matroid is an excluded
minor, we must also show that \emph{every} proper minor passes the test. The
representation in Theorem~\ref{main:relax} provides this part. For the
other part we compare coefficients at sets differing by one exchange.
Suppose $f$ vanishes outside the $r$-sets. For $(r-1)$-sets $S,T$
outside $X$ differing by one exchange, put
$iS=S\cup\{i\}$ and similarly for other labels. When the denominators
are positive, an SOS representation would give squared distances
\begin{equation}\label{eq:local}
 \rho_{ij}(S,T)=\frac{f(ij(S\cap T))f(S\cup T)}{f(iS)f(iT)}.
\end{equation}
In the Bernstein--Walsh family the missing sets in \eqref{eq:bad} force
successive distances to be zero, but the omitted link $B_t$ forces the
endpoints apart. In the representation proof, relaxing one set cuts the
chain of equalities and permits different directions on its two sides.

A matroid has the \emph{weak half-plane property} if some positive
weighting of its bases gives a real stable polynomial, that is, a
polynomial with no zero when all variables have positive imaginary part.
For even ranks we can combine Theorem~\ref{main:rank} with two known
properties of the family.

\begin{principal}[Stable weights without SOS-Rayleigh weights]\label{main:even}
Fix an even integer $r\ge6$. For every $n\ge0$, the matroid
$K(r,r/2+n+2)$ has rank $r$ on $r+2n+6$ elements. It satisfies
Ingleton's inequality and has the weak half-plane property, but admits
no positive SOS-Rayleigh weighting. Every proper minor has a rational
representation and admits a positive determinantal weighting.
\end{principal}

The stable weighting and the impossibility assertion have different
quantifiers. We exhibit one stable weighting, whereas the obstruction
applies to every choice of positive basis coefficients. In particular it
cannot be inferred just from a failure for the unweighted polynomial.

\subsection{Limits of matchings circuits}
A \emph{matchings circuit}
is a finite undirected graph with labeled outgoing edges, nonnegative
real edge weights and nonnegative vertex fugacities. Each outgoing edge
is incident with one vertex. Several may have the same incident vertex.
A matching uses at most one edge at each vertex. Its weight is the product
of the weights of its chosen edges and the fugacities of its unmatched
vertices. The signature $f(S)$ sums the weights of matchings using exactly
the outgoing edges in $S$. We allow nonplanar graphs and zero weights.

First distinguish all outgoing edges by their labels in $E$. Denote by
$\K_E$ the coefficientwise closure of all nonnegative multiples of
signatures, and by $\mathcal C_E$ the laws obtained by normalizing nonzero
signatures by their total weight. When two matchings are superposed, the
alternating paths joining $i$ to $j$ index nonnegative Gram coordinates.
They yield a version of \eqref{eq:local} that also controls errors
off the homogeneous layer. In particular, no positive weighting of
the bases of $K(r,t)$ lies in $\K_E$.
The assertion about proper minors in Theorem~\ref{main:rank} concerns
$\adm$, not this latter property.

\subsection*{Nonnegative coordinates}
The signs of the path coordinates matter even when the support contains
every set of the prescribed size. Recall that $f$ is \emph{even-windable}
if each product $f(S)f(T)$ splits into nonnegative summands indexed by
pairings of $S\triangle T$, invariant under toggling any one paired block
in both inputs while keeping the pairing fixed \cite{mcq}.

\begin{principal}\label{main:ten}
There is a law $q$ on ten terminals, supported exactly on the $45$ pairs,
that is even-windable and has $P_q$ SOS-Rayleigh, yet $q\notin\K_E$.
For every $i\ne j$ the symmetric matrix of $\Delta_{ij}P_q$ on the eight
remaining variables is entrywise positive.
\end{principal}

The obstruction is a copositive test on one of these matrices. Thus even
all the ordinary sum-of-squares tests and the winding identities together
do not suffice. In contrast, the uniform law on the same support is
realized on $K_{8,10}$ with unit weights, zero fugacities and an outgoing
edge at each vertex of the larger part: each prescribed pair has $8!$
completions.

\subsection*{Approximation with growing graphs}
Write $578$ for $\{5,7,8\}$, and similarly for other sets. Following
Ercan~\cite[(1.2)]{ercan}, put
\[
 \F=\{1234,1256,1278,3456,3478\},\qquad
 \V=\binom{[8]}4\setminus\F,\qquad p_V=P_{\mathbf1_{\V}}.
\]
The pairs $(X,C_2,C_1,C_3)$ of $K(4,3)$ correspond respectively to
$(12,34,56,78)$. Ercan asks whether a sequence of nonnegative matchings
circuits with eight labeled terminals and unboundedly many internal
vertices can approximate the uniform law on these $65$ bases in total
variation \cite[Question~6.1]{ercan}. Theorem~\ref{main:distance} answers
this question. First consider the more general model in which labels may
repeat. Identifying the variables within $12,34,56,78$ gives
\begin{equation}\label{eq:hv}
 h(a,b,c,d)=c^2d^2+4(a+b+c+d)(abc+abd+acd+bcd).
\end{equation}
Allow any finite number of outgoing edges to carry the same label.
A matching now records a vector of counts, one per label. For $r$ labels
let $\mathcal G_r$ be the set of nonnegative multiples of these grouped
signatures, viewed as coefficient arrays on $\mathbb N^r$. There is no
bound on the number of vertices or on the number of outgoing edges.
Write $\Nw(T)$ for the convex hull of the exponent vectors of the nonzero
terms of $T$, and $T_{\max}$ for its highest-degree homogeneous part.

\begin{principal}\label{main:grouped}
Let $T$ be a nonzero polynomial in $r$ variables with nonnegative
coefficients. Suppose that for $v\in\mathbb N^r$ and an integer $m\ge1$,
\[
 \Nw(T_{\max})=v+m\Nw(P),\qquad
 (r,P)=(4,h)\ \text{or}\ (8,p_V).
\]
Then the coefficient array of $T$ lies outside the coefficientwise
closure of $\mathcal G_r$. At each fixed external field $z\in\R_{>0}^r$,
the count law with masses $[x^u]T(x)\,z^u/T(z)$ has positive total variation
distance from the set of grouped circuit laws.
\end{principal}

For a fixed topology and terminal labeling, Ercan's Theorem~4.1 excludes
$T/T(\mathbf1)$ from the coefficientwise closure of normalized circuit
polynomials. For each individual circuit the supremum of the total
variation distance over positive external fields is one.
Here the field is fixed in advance. The gap may depend on the target
and the field. The proof must handle an additional difficulty: the same
count can arise from many different terminal sets, and a growing sequence
of graphs need not admit a common finite space of such sets.

\subsection*{Quantitative bounds}
For laws $p,q$ on the same discrete space use
$\tv(p,q)=\frac12\sum_S|p(S)-q(S)|$. In particular no conditioning on
cardinality is allowed. Put $\nu=\mathbf1_{\V}/65$.

\begin{principal}\label{main:distance}
The optimal error for the uniform V\'amos basis law satisfies
\begin{equation}\label{eq:interval}
 \frac1{208}<\inf_{p\in\mathcal C_{[8]}}\tv(p,\nu)
       \le\frac{2\sqrt{46}-11}{65}.
\end{equation}
A circuit on $20$ vertices has error exactly $(2\sqrt{46}-11)/65$. For $k\ge1$,
if $p$ is a probability law in $\K_{[k]\times[8]}$, then
\begin{equation}\label{eq:power}
 \tv(p,\nu^{\otimes k})\ge
 \max\left\{\frac1{208},\ 1-\left(\frac{973}{975}\right)^{k/2}\right\}.
\end{equation}
No independence is required of $p$.
\end{principal}

In particular, the answer to \cite[Question~6.1]{ercan} is negative.
The bounds in \eqref{eq:interval} come from different arguments. The lower bound compares all complementary pairs of triples
and uses three-step walks. The amplification estimate instead uses a
five-step walk and a bound on the Hellinger affinity of conditional laws.

\subsection*{Relation to previous obstructions}
McQuillan~\cite[Lemma~28]{mcq} proved that matchings circuits are windable and
asked whether windability suffices. Ercan~\cite[Theorem~1.1]{ercan}
proved that $\mathbf1_{\V}$ is even-windable and that no nonnegative
matchings circuit has support $\V$. The sharp $\ell_\infty$ error $1/10$ in
\cite[Theorem~5.1]{ercan} concerns the fifteen normalized four-label
subset ranks, not coefficient laws. Br\"and\'en's obstruction to determinantal
representations of powers \cite{branden} also uses ranks. The change of
quantifiers in Theorem~\ref{main:grouped} concerns limits of coefficients,
which need not preserve the top support of the approximants.

A qualitative negative answer for the uniform law also follows by
combining known results; we give this deduction at the end of
Section~\ref{sec:walk}. It does not supply the bound in \eqref{eq:interval}.

\subsection*{Organization}
Section~\ref{sec:class} proves Theorem~\ref{main:relax} in the more
general setting of two omissions. The exchange test in
Section~\ref{sec:walk} gives Theorems~\ref{main:rank} and~\ref{main:even}
in Section~\ref{sec:rank}. Section~\ref{sec:supports} isolates the
V\'amos exchanges needed for the distance estimates. The signs of the
path coordinates give the rank-two separation in Section~\ref{sec:pentagon};
marking terminals gives the grouped obstruction in Section~\ref{grp:section}.
Sections~\ref{bd:section} and~\ref{rep:section} prove the distance and
repetition bounds of Theorem~\ref{main:distance}.

\section{Two omissions from the cyclic list}\label{sec:class}

Restore $B_t$ to the list in \eqref{eq:bad} and omit any two distinct
members of the resulting list of $2t$ sets. Call a set remaining on
the list \emph{prescribed}. We seek an $r$-row matrix on $U\cup X$ whose
singular $r$-column submatrices are exactly the prescribed sets.
A vertex $a$ of the cycle on $[t]$ is active if $A_a$ is prescribed.
Retain the edge $a,a+1$ if $B_a$ is prescribed. Let $G$ be the graph
on the active vertices with the retained edges between them.

\begin{theorem}[Two omissions]\label{thm:two}
Consider the prescribed sets and their complements, with the cyclic
indexing below. The required matrix exists over every infinite field if,
on each side of rank four, every component of $G$ has at most two
vertices. If this condition fails, no field admits such a matrix.
\end{theorem}

\subsection{Orientation and the obstruction}
Put $N=2t$ and $d=N+2-r$. Complementation exchanges rank $r$ and
corank $d$. Indeed, put $C'_a=U\setminus B_a$ for all $a$, including
indices of omitted sets. These intervals have length $d-2$ and their
starts are spaced by two. Since $B_a\cap B_{a+1}=C_{a+1}$, we have
\[
             B_a^c=A'_a,\qquad A_{a+1}^c=B'_a.
\]
The complements here are in $U\cup X$. The interval identity holds
also at the wraparound since $r\le N-2$. Taking a matrix whose rows
form a basis of the kernel interchanges complementary maximal minors
as regards vanishing.

Suppose that $z$ vertices and $e$ edges are omitted, so $z+e=2$.
Complementation exchanges $z$ and $e$. Since $r+d=(t+z)+(t+e)$, we
can choose an orientation satisfying
\begin{equation}\label{eq:orientation}
                           d\ge t+z.
\end{equation}
If a side has rank four and $t\ge4$, choose that side: $2t-2\ge t+z$.
For $t=3$ neither side can contain a three-vertex path, since there are
only four prescribed sets. Use the unprimed notation in the chosen
orientation, allowing a common cyclic shift of the rim.

The components of $G$ are paths, with isolated vertices allowed.
There are $1\le\kappa\le2$ components: removing two vertices or edges
from a cycle leaves at most two nonempty paths. Adjacent active vertices
in the same component have their edge retained, since if it were omitted
the second omission would break the other route. For the same reason,
if both neighbors of an inactive vertex are active and both incident
edges are retained, those neighbors lie in different components.

Suppose $r=4$ and a component contains three consecutive vertices.
Then $t\ge4$. Their three rim pairs together with $X$ support exactly
five prescribed sets: the three spokes and the two successive links.
The outer rim pairs are not adjacent. Their union is a basis, so the
restriction would be the V\'amos matroid, which is not representable
over any field. This proves necessity, also on the complementary side.

\subsection{Constructing a matrix}
Assume the condition in Theorem~\ref{thm:two}. Work over an arbitrary
infinite field $\mathbb F$. We use the following linear version of
Rado's theorem~\cite{rado}.

\begin{lemma}[Simultaneous linear Hall criterion]\label{del:hall}
For a finite family $(W_e)_{e\in E}$ of subspaces of a finite-dimensional vector space over an infinite field,
there exist $v_e\in W_e$ such that, for every $S\subseteq E$,
\[
 (v_e)_{e\in S}\text{ is independent}
 \quad\Longleftrightarrow\quad
 \dim\Bigl(\sum_{e\in T}W_e\Bigr)\ge |T|
 \quad\text{for every }T\subseteq S.
\]
\end{lemma}
\begin{proof}
Necessity holds for every choice. Replace the spaces one at a time by
spans of single vectors. At label $a$ choose $v_a\in W_a$ outside
every sum of other current spaces that does not contain $W_a$.
This is possible by subspace avoidance inside $W_a$.

Suppose $S$ satisfies all the inequalities before this replacement.
Only $T\subseteq S$ containing $a$ need be checked. Write
$U=\sum_{e\in T\setminus\{a\}}W_e$. If $W_a\subseteq U$ the sum
for $T$ is unchanged. Otherwise its new dimension is $\dim U+1$,
which is at least $|T|$ by the inequality for $T\setminus\{a\}$.
Thus every such $S$ still satisfies all the inequalities. After the
last replacement the inequality for $T=S$ gives independence.
\end{proof}

Write $\mathbb F^D$ for the coordinate subspace supported on $D$.
For each component $K$ choose a distinct line $L_K$ in $\mathbb F^X$
spanned by a vector with both coordinates nonzero. Form a matrix $H$
with $d$ rows on $U\cup X$ by choosing one row from each of these spaces:
\begin{enumerate}
\item $\mathbb F^{C_a}\oplus L_K$ for each active vertex $a$ of $K$;
\item $\mathbb F^{B_a}$ for each retained edge with at least one inactive
endpoint, called an \emph{explicit link};
\item as many copies of $\mathbb F^{U\cup X}$ as are needed to reach $d$ rows.
\end{enumerate}
There are $t-z-\kappa$ edges in $G$, so the first two rules use
\begin{equation}\label{eq:rows}
 m=(t-z)+(t-e)-(t-z-\kappa)=t-e+\kappa\le d-2+\kappa\le d
\end{equation}
rows by \eqref{eq:orientation}. For a prescribed set $S$ the square
submatrix of $H$ on $S^c$ is singular for every choice of parameters.
A spoke or explicit link makes one row zero. An edge of $G$ puts both
endpoint rows on the same line after projection.

\subsection{Excluding unintended dependencies}
Fix an unprescribed $r$-set $S$. We verify that the row spaces projected
onto $S^c$ admit independent representatives. A subfamily containing a
free row spans the whole $d$-dimensional space. Otherwise take $a$ vertex
rows from $h$ components and $b$ explicit links, with $q=a+b>0$.
The selected vertices and both endpoints of the selected links together
touch $p$ vertices. Write $W$ for the union of the $C_i$ at these $p$
vertices and put $c=|S\cap X|$. The projected span has dimension
\begin{equation}\label{eq:rowhall}
 D=|W\setminus S|+\min(h,2-c)\ \ge\ |W|-r+h.
\end{equation}
Indeed, all the available rim coordinates are free, and the $h\le2$
lines span $h$ dimensions before projection. We need $D\ge q$.

If $W=U$, then $D\ge d-2+h$. For each unused component at least one
vertex row is absent. Thus $q\le m-(\kappa-h)\le d-2+h$ by \eqref{eq:rows}.
Otherwise cut the cycle at an uncovered point. In order of their starts,
each interval after the first adds at least two labels, since the starts
are separated by at least two and each length is at least two. Hence
\begin{equation}\label{eq:intervalunion}
            |W|\ge r-4+2p,\qquad D\ge 2p-4+h.
\end{equation}
We have $p<t$, so the selected links form a forest and $b\le p-1$.

\emph{At least three vertices.} If $a\le p-3+h$, add $b\le p-1$ and
apply \eqref{eq:intervalunion}. If $a=p$, no explicit link is possible,
and $q=p\le2p-4+h$ since $h\ge1$. This leaves $a=p-1$ and $h=1$.
All selected links must touch the one vertex without a selected vertex
row, so $b\le2$. This suffices unless $p=3$ and $b=2$. In that case
both neighbors of an inactive vertex have been selected and both incident
links are retained. Those neighbors belong to different components,
contrary to $h=1$.

\emph{One or two vertices.} For $p=1$ the lone row space has coordinate support $A_i\ne S$
and hence has nonzero projection. For $p=2$ with an explicit link, $b=1$,
$a\le1$ and $W=B_i\ne S$. The rim contributes at least one dimension.
If $a=1$ the centers contribute another unless $c=2$, in which case
the rim alone contributes at least two.

For two vertex rows we have $|W|\ge r$. Failure requires $|W|=r$,
$h=1$ and $S=W$: if $c=2$ the rim supplies two coordinates, and if
$c\le1$ we have a center dimension in addition to any remaining rim
coordinates. For $r\ge5$ nonadjacent starts would add at least
$\min(4,r-2)\ge3$ labels after the cut. For $r=4$ adjacency follows
from the component size bound and $h=1$. In either case the common edge
is retained, so $S$ would be prescribed.

This proves the dimension inequalities. By Lemma~\ref{del:hall}, for
each unprescribed $S$ the determinant on $S^c$ is a nonzero polynomial
in the row parameters. Their finite product is nonzero somewhere over
$\mathbb F$. Make that simultaneous choice. There is an unprescribed
set containing just one center, so $H$ has full row rank. Projection of
$\ker H$ onto $S$ is injective exactly when $H_{S^c}$ is nonsingular.
Taking a basis of the kernel as rows and undoing the orientation if
necessary proves Theorem~\ref{thm:two}.

\begin{proof}[Proof of Theorem~\ref{main:relax}]
One omission is $B_t$. In rank four this turns the cycle into a path;
omitting $A_s$ leaves lengths $s-1,t-s$, and omitting $B_s$ leaves
$s,t-s$, counting vertices and discarding zeros. In corank four,
complementation removes vertex $t$. The second omission cuts edge
$s-1,s$ for $A_s$ or removes vertex $s$ for $B_s$. The resulting lengths
are $s-1,t-s$ or $s-1,t-1-s$, respectively. Theorem~\ref{thm:two}
gives the table and the unrestricted interior conclusion.
\end{proof}

\section{The exchange test}\label{sec:walk}

\subsection{Rayleigh differences}
We record the distinction between supports and polynomials. Kummer and
Sert~\cite[Definition~2.11]{ks} call a matroid SOS-Rayleigh when its
\emph{unweighted} basis polynomial is SOS-Rayleigh. Their study of matroids
on eight elements includes exact certificates for failures of that test
\cite[Theorem~5.13]{ks}. We ask instead whether the support admits at
least one positive SOS-Rayleigh weighting, in the same spirit as the weak
half-plane property of Choe, Oxley, Sokal and Wagner~\cite{cosw}.
By the Rayleigh criterion \cite[Theorem~5.6]{bray}, a nonzero real
multiaffine polynomial is stable if and only if its Rayleigh differences
are nonnegative on all real inputs. A sum of squares implies that
nonnegativity. The obstruction to membership in $\adm$ must rule out
every positive weighting; it need not rule out stability.

The class $\adm$ is minor-closed. Indeed, setting a variable to zero
preserves the SOS condition on all remaining pairs. If $P=P_0+z_e P_1$,
the coefficient of $z_e^2$ in $\Delta_{ij}P$, for $i,j\ne e$, is
$\Delta_{ij}P_1$. Each polynomial being squared has degree at most one in
$z_e$, since the leading terms of real squares cannot cancel identically.
Thus $\Delta_{ij}P_1$ is a sum of squares as well
\cite[Theorem~2.12]{ks}. These operations give deletion and contraction,
using the nonzero section in the loop and coloop cases. The surviving
coefficients stay positive.

\begin{lemma}\label{lem:det}
Every real-representable matroid belongs to $\adm$.
\end{lemma}
\begin{proof}
We recall the determinant argument \cite{cosw,kpv}. Let $V$ be a full
row rank representation with columns $v_e$. Put
$A=\sum_e z_e v_e v_e^\top$. By Cauchy--Binet,
\[
 P=\det A=\sum_{B\text{ basis}} (\det V_B)^2 z^B.
\]
Over the rational function field, $A$ is invertible and
$\partial_iP=P v_i^\top A^{-1}v_i$. Differentiating in $z_j$ and using
$\partial_j A^{-1}=-A^{-1}v_jv_j^\top A^{-1}$ yields the polynomial identity
\[
 \Delta_{ij}P=(v_i^\top\operatorname{adj}(A)v_j)^2.
\]
For rank zero take $P=1$.
\end{proof}

Fix $i\ne j$ and let $f$ vanish outside the $d$-sets, where $d\ge2$.
Write $a_S=f(iS)$ and $b_S=f(jS)$ for $(d-1)$-sets avoiding $i,j$.
Say that $S,T$ are adjacent if $S=Rx$ and $T=Ry$, where $x\ne y$ and
$x,y\notin R$. Write $U=Rxy$ and
\[
                   H_{ST}=f(ijR)f(U).
\]
The Gram comparison below uses just the diagonal and the entries at
adjacent indices. For the corresponding coefficient equations for the
unweighted basis polynomial see Gao and Wagner~\cite[Section~2.3, (2.3)]{gw}.

\begin{lemma}\label{lem:sos}
If $\Delta_{ij}P_f$ is a sum of squares, then there are real vectors
$w_S$, one for each $S$ with $a_S>0$, such that
\[
 \norm{w_S}^2=\frac{b_S}{a_S},\qquad
 \norm{w_S-w_T}^2=\rho_{ij}(S,T)\quad(S,T\text{ adjacent}).
\]
\end{lemma}
\begin{proof}
Write $P_f=P_{00}+z_iP_{10}+z_jP_{01}+z_i z_jP_{11}$ with the four
sections independent of $z_i,z_j$. Then
$\Delta_{ij}P_f=P_{10}P_{01}-P_{00}P_{11}$. Write this difference as
$\sum_\lambda g_\lambda^2$. Each $g_\lambda$ is independent of $z_i,z_j$
and multiaffine in the remaining variables by the leading-term argument
above. Since the difference is homogeneous of degree $2d-2$, comparing both
the highest and lowest homogeneous parts shows that each nonzero
$g_\lambda$ is homogeneous of degree $d-1$. The assertion also holds
with zero vectors if the difference vanishes identically.

Set $v_S=([z^S]g_\lambda)_\lambda$. Comparing the coefficient of
$(z^S)^2$ gives $\norm{v_S}^2=a_S b_S$. For adjacent $S,T$, the only
ordered splittings of $(z^R)^2 z_xz_y$ into squarefree monomials of
degree $d-1$ are $(S,T)$ and $(T,S)$. In $P_{00}P_{11}$ the degrees
are $d$ and $d-2$, forcing $(U,R)$. Consequently
\begin{equation}\label{eq:gramadj}
 2\ip{v_S}{v_T}=a_S b_T+a_T b_S-H_{ST}.
\end{equation}
Taking $w_S=v_S/a_S$ proves the assertion.
\end{proof}

\subsection{Alternating paths in matchings circuits}\label{sec:path}
We now allow mass on \emph{all} layers. Extend $a_S,b_S$ to all subsets
of $E\setminus\{i,j\}$ and put $e_S=f(ijS)f(S)$. The coefficient
comparison in \eqref{eq:gramadj} has a replacement with explicit errors.

For now let $f$ be the signature of a fixed circuit.
Superpose a red matching of boundary $iS$ and a blue matching of boundary
$jT$, retaining both copies of a shared edge. Regard each outgoing edge
as ending at its own exterior leaf. A shared edge forms an isolated
doubled component. Every component starting at a singly occupied outgoing
edge is a path. Let $G_{ST}$ be the sum of product
weights for pairs in which $i$ and $j$ lie on the same alternating path.

\begin{lemma}\label{lem:gram}
There are vectors $v_S$ with nonnegative coordinates in a common Euclidean space such that
$G_{ST}=\ip{v_S}{v_T}$ and
\begin{equation}\label{eq:diag}
 0\le a_S b_S-G_{SS}\le e_S.
\end{equation}
\end{lemma}
\begin{proof}
Index the coordinates by simple paths $P$ from leaf $i$ to leaf $j$
whose alternating coloring starts red and ends blue. Let $w(P)$ be the
product of the edge weights on $P$. Delete its internal vertices and
all incident edges, and write $z_P(S)$ for the remaining signature,
assigning zero if a required edge has disappeared. Then
\[
 (v_S)_P=\sqrt{w(P)}\,z_P(S),\qquad
 G_{ST}=\sum_P w(P)z_P(S)z_P(T).
\]
Every internal vertex on $P$ is matched in both colors. The two
completions are therefore independent, and restoring the uniquely
colored path in any two completions recovers the pair. This includes
the two-edge path when $i$ and $j$ have the same incident vertex.

For a pair counted by $a_Sb_S$ but missed by $G_{SS}$, the path from
$j$ must end internally: no other outgoing edge except $i$ differs in
color occupancy. Exchange colors along this path. The unmatched status
at the internal endpoint changes color, so its fugacity is still paid
once. The product weight is unchanged, and the new boundaries are
$(ijS,S)$. The same exchange recovers the pair, proving the upper bound.
\end{proof}

For adjacent $S=Rx,T=Ry$ let $U=Rxy$ as before and abbreviate
\begin{align*}
 H&=f(ijR)f(U), & L&=f(R)f(ijU),\\
 M&=f(iR)f(jU), & N&=f(ijS)f(T)+f(ijT)f(S).
\end{align*}
\begin{lemma}\label{lem:switch}
For $Q=a_S b_T+a_T b_S-2G_{ST}$ one has
\begin{equation}\label{eq:switch}
 H-L-M\ \le\ Q\ \le\ H+L+N.
\end{equation}
\end{lemma}
\begin{proof}
By symmetry of $G$, $Q$ counts the pairs of boundaries $(iS,jT)$ and
$(iT,jS)$ in which $j$ does not reach $i$. Switch the path starting at
$j$. If it ends at $x$ or $y$, the new boundaries are $(ijR,U)$ or
$(ijU,R)$. An internal endpoint gives $(ijS,T)$ or $(ijT,S)$. Switching
again recovers both the pair and its original boundaries. This proves the
upper bound.

For the reverse estimate start from $(ijR,U)$. If the path from $j$
ends at $x$ or $y$, switching gives a pair counted by $Q$, since the same
path still avoids $i$. If it ends at $i$ the image has boundaries
$(R,ijU)$, and an internal endpoint gives $(iR,jU)$. Hence $H\le Q+L+M$.
\end{proof}

For $r,s\ge0$ let $B_{ST}(r,s)=(r a_S-s a_T)(r b_S-s b_T)$. Define
\begin{align*}
 \ell_{ST}(r,s)&=B_{ST}(r,s)+rs(H-L-M)-r^2e_S-s^2 e_T,\\
 u_{ST}(r,s)&=B_{ST}(r,s)+rs(H+L+N).
\end{align*}
Expanding the square and using \eqref{eq:diag} and \eqref{eq:switch} gives
\begin{equation}\label{eq:sandwich}
 \ell_{ST}(r,s)\le\norm{r v_S-s v_T}^2\le u_{ST}(r,s).
\end{equation}
Two features of the construction will be important. First, the same
kernel supplies the distances for all adjacent pairs. Second, the
coordinates in Lemma~\ref{lem:gram} are nonnegative.

\subsection{An inequality for exchange walks}

Let $S_0,\ldots,S_m$ avoid $i,j$. Suppose that consecutive sets are
adjacent and that the endpoints are also adjacent. Use subscripts $k,l$
for quantities at $S_k,S_l$ and put $a_k=a_{S_k}$.

\begin{proposition}\label{prop:certificate}
For every $f\in\mathcal K_E$ and $r_0,\ldots,r_m\ge0$,
\begin{equation}\label{eq:certificate}
 \ell_{0m}(r_0,r_m)\le m\sum_{k=0}^{m-1}u_{k,k+1}(r_k,r_{k+1}).
\end{equation}
If $f$ vanishes outside one cardinality and all $a_k$ are positive, then
\begin{equation}\label{eq:ratio}
 \frac{H_{0m}}{a_0a_m}\le
 m\sum_{k=0}^{m-1}\frac{H_{k,k+1}}{a_ka_{k+1}}.
\end{equation}
\end{proposition}
\begin{proof}
For a signature, telescope $r_0v_{S_0}-r_mv_{S_m}$ along the walk.
Cauchy--Schwarz bounds its squared norm by $m$ times the sum of the
squared increments. Apply \eqref{eq:sandwich} on both sides. For fixed
scales the result is a homogeneous quadratic inequality in the signature
entries. It survives scaling and passage to a limit, without comparing
vector spaces from different graphs.

Now take $r_k=1/a_k$. Then $r_ka_k=1$, so every $B$ in the estimates
vanishes regardless of the values of the $b$'s. Since $f$ is concentrated
on the layer of size $|S_k|+1$, the terms $L,M,N,e_{S_k}$ vanish as well.
This gives \eqref{eq:ratio}.
\end{proof}

\begin{corollary}[Zero exchanges]\label{cor:zero}
Suppose $f$ is supported on $d$-sets. Form a graph on the $(d-1)$-sets
$S$ avoiding $i,j$ with $f(iS)>0$. Join adjacent sets $S,T$ when
$H_{ST}=0$. If $\Delta_{ij}P_f$ is a sum of squares or $f\in\K_E$,
then any two vertices in the same component that differ by one exchange
are joined.
\end{corollary}
\begin{proof}
Along a walk of zero exchanges the vectors of Lemma~\ref{lem:sos} are
identical, or the right side of \eqref{eq:ratio} is zero, respectively.
\end{proof}

The test is asymmetric in $i,j$: the vertices require $f(iS)>0$ but
there is no positivity assumption on $f(jS)$. Moreover, whether a walk
violates the test depends only on the support of $f$.

\subsection*{A qualitative deduction for the uniform law}
For the uniform law alone, qualitative non-approximation can also be
deduced by combining earlier results. McQuillan uses rational parameters and
unweighted outgoing edges. The same weight-preserving construction works
for nonnegative real parameters with the outgoing factors retained.
Pin the extra edge in McQuillan's
parity extension \cite[Lemma~26]{mcq} to zero. This retains the even
coefficients and allows all fugacities to be set to zero. Separate the
terminal vertices by subdivisions as in \cite[Lemma~3.1]{ercan}. For the
resulting graph of even order $N$, use the matching polynomial with
internal edge weights $-w_e$ and variables at uncovered vertices. Set
nonterminal variables to zero and absorb the outgoing weights into the
terminal variables. A surviving term on $S$ uses $(N-|S|)/2$ internal
edges. Up to a constant sign this gives
\[
             \sum_{|S|\ {\rm even}}(-1)^{|S|/2}f(S)z^S.
\]
The Heilmann--Lieb path identity \cite{hl}, in the weighted form of
\cite[Lemma~8]{spier}, expresses its Rayleigh differences as nonnegative
linear combinations of squares of path-deleted matching polynomials.
In fixed arity the degrees are bounded. The sum-of-squares cone is closed:
in a basis orthonormal on a box, the integral of a sum of squares is
the trace of a positive semidefinite Gram matrix. Bounded traces allow
passage to a convergent subsequence. Since the signs are positive on
four-sets, the non-SOS example of Kummer, Plaumann and Vinzant
\cite[Example~5.11]{kpv} excludes the uniform V\'amos law.

\section{The Bernstein--Walsh obstruction}\label{sec:rank}

The test of Corollary~\ref{cor:zero} is particularly simple on the
original cyclic intervals. Moving a window by one position alternates
between forbidden intersections and forbidden unions. In contrast to
the representation argument, this part works up to both boundary ranks.

\begin{proof}[Proof of Theorem~\ref{main:rank}]
Use the centers $i,j$ of \eqref{eq:bw}. For an integer $a$, let $S_a$
be the cyclic interval of length $r-1$ starting at $a$ on the rim.
Position zero denotes $2t$. Consider
\[
                   S_0,S_1,\ldots,S_{2t-1}.
\]
All these sets avoid the centers and adjoining $i$ gives a basis:
no forbidden set contains just one center. Consecutive windows are
adjacent, including the last and first. The successive intersections
and unions satisfy
\begin{align*}
 X\cup(S_{2s-2}\cap S_{2s-1})&=A_s &&(1\le s\le t),\\
      S_{2s-1}\cup S_{2s}&=B_s &&(1\le s\le t),
\end{align*}
where $S_{2t}=S_0$. The successive zero factors on the open walk are
therefore
\[
        A_1,\ B_1,\ A_2,\ B_2,\ \ldots,\ B_{t-1},\ A_t.
\]
The closing union $B_t$ is a basis. The closing intersection is the
interval of length $r-2$ starting at $2t$. It cannot be a $C_s$, since
the start of a proper nonempty cyclic interval is unique and all the
$C_s$ start in odd positions. Adding $X$ therefore gives a second basis.
The closing $H$ is positive, contradicting Corollary~\ref{cor:zero}
under either an SOS representation of $\Delta_{ij}P_f$ or membership in
$\K_E$.

Now suppose $5\le r\le 2t-3$. Each element $e$ lies in a forbidden set
$H$ and is avoided by another $H'$. For rim elements use the cyclic
intervals $C_s$, whose lengths and complementary lengths are at least
two. For the centers use one set of each type. No element is a loop or
coloop. The deletion of $e$ is unchanged if one first relaxes $H$,
since the new basis contains $e$. The contraction of $e$ is unchanged
if one first relaxes $H'$, since the new basis avoids $e$. This is the
minor argument suggested after \cite[Conjecture~14]{bw}. By
Theorem~\ref{main:relax} both minors are rationally representable.
Further deletions restrict the columns; contraction of a nonloop passes
to the quotient by its column span, and contraction of a loop is deletion.
Thus every proper minor belongs to $\adm$ by Lemma~\ref{lem:det}.
For any fixed $r\ge5$ there are arbitrarily large $t$ in this range.
\end{proof}

\subsection{Stable weights and rational minors}
\begin{proof}[Proof of Theorem~\ref{main:even}]
Let $r=2d$ and group the rim into the pairs $P_s=\{2s-1,2s\}$.
Regard $X$ as one further pair. Every $C_s$ consists of $d-1$ consecutive
rim pairs. Thus each set in \eqref{eq:bad} consists of $d$ whole pairs.
Make their index sets the edges of a $d$-uniform hypergraph $H$ on the
$t+1$ pairs. The matroid $K(2d,t)$ is exactly the doubled hypergraph
matroid $V_H$ of Amini and Br\"and\'en~\cite[Theorems~6.3 and~6.4]{ab}.
It therefore has the weak half-plane property.

For clarity, let $g$ be the collection of $d$-element nonedges of $H$,
write $x_S=\prod_{a\in S} x_a$, and denote the elementary symmetric
polynomials by $e_k$. One can take the polarization of
\begin{equation}\label{eq:stable}
 e_{d+1}(x)e_{d-1}(x)+\frac{1}{4(d+1)}\sum_{S\in g}x_S^2.
\end{equation}
This is the special case $a(S)=\mathbf1_{S\in g}/3$ of
\cite[Theorem~9.4]{ab}, after division by four. Polarization replaces
$x_a$ by $(u_a+v_a)/2$ and $x_a^2$ by $u_av_a$ in each monomial and
preserves stability by \cite[Theorem~9.2]{ab}. The product of elementary functions accounts for
exactly the $2d$-sets that do not consist of whole pairs. Indeed, if
there are $b$ whole pairs and $2(d-b)>0$ singletons, assign all $b$
whole pairs to both factors and assign $d+1-b$ singletons to the first
factor, leaving $d-1-b$ for the second. Conversely the factors have
different degrees, so their index sets cannot coincide. The remaining
sum supplies exactly the allowed whole-pair sets.

Now $t=d+n+2$ gives $2t+2=r+2n+6$ and $5\le r\le 2t-3$.
Ingleton's inequality follows from \cite[Proposition~13]{bw}, or from
the rank comparison below. Theorem~\ref{main:rank} rules out every
positive SOS-Rayleigh weighting and gives rational representations of
all proper minors. The determinant in Lemma~\ref{lem:det} supplies their
positive weights.
\end{proof}

The smallest example, $K(6,5)$, is precisely the matroid in
\cite[Example~6.2]{ab}. In that notation take $A$ as the center pair
and $D,B,C,E,F$ as the rim pairs in cyclic order. The nine hyperedges are
\[
 \underbrace{ABD,\ ABC,\ ACE,\ AEF,\ ADF}_{\text{spokes}},\qquad
 \underbrace{BCD,\ BCE,\ CEF,\ DEF}_{\text{links}}.
\]

A homogeneous multiaffine polynomial is \emph{weakly determinantal} if
some positive integral power admits a determinantal representation by
a linear pencil with positive semidefinite coefficient matrices. Such a
polynomial is SOS-Rayleigh \cite[Corollary~4.3]{kpv}, as stated in
\cite[Theorem~5.12]{ks}. Therefore no positive
basis weighting in Theorem~\ref{main:rank} is weakly determinantal.
This corollary applies separately to each weighting; it does not require
the coefficients to be equal.

\subsection{What rank inequalities see}
A single relaxation preserves considerably more than the five ranks
needed on one side of Ingleton's inequality. We use the observation that
relaxing a circuit-hyperplane changes just one rank coordinate; compare
\cite[proof of Lemma~3.1]{nvp} and \cite[proof of Theorem~7]{dfz}.

\begin{corollary}\label{cor:transfer}
Let $M=K(r,t)$ with $5\le r\le2t-3$. For any collection of fewer than
$2t-1$ subsets of $E(M)$ there is a rationally representable matroid
on the same ground set that agrees with $M$ on their ranks and has
rank at least that of $M$ on every other subset.
\end{corollary}
\begin{proof}
Choose a circuit-hyperplane $H$ in \eqref{eq:bad} outside the collection.
Its relaxation is rationally representable by Theorem~\ref{main:relax}.
All proper subsets of $H$ were independent and all proper supersets
spanned. Thus only the rank of $H$ increases.
\end{proof}

For example, abbreviate union by juxtaposition and write $h$ for rank.
Ingleton's inequality reads
\begin{align*}
 h(A)+h(B)+h(CD)+h(ABC)+h(ABD)\\
 \le h(AB)+h(AC)+h(AD)+h(BC)+h(BD).
\end{align*}
Choose the five sets on the right in Corollary~\ref{cor:transfer}.
Since $t\ge4$, the right side is unchanged while the left side cannot
decrease. The inequality for rational subspaces therefore implies it
for $M$. More generally, if a linear inequality $\sum_S c_S h(S)\ge0$
valid for rational representations fails on $M$, then $c_H>0$ for
every $H$ in \eqref{eq:bad}: otherwise relaxing that $H$ would preserve
the violation. Coefficients here are collected on distinct subsets of
the ground set, not on names of input variables.

Mayhew, Newman and Whittle~\cite[Section~4]{mnw} and Cameron and
Mayhew~\cite{cm} study matroids associated with Kinser's hierarchy.
Their matroids are different from $K(r,t)$; in particular,
\cite[Lemma~4.6]{mnw} treats two specified relaxations of a Kinser
matroid. Here we keep the rank fixed. Let $M_m=K(5,m)$, $m\ge4$. Relabel the
rim $1,2,\ldots,2m$ as $x_0,y_0,x_1,y_1,\ldots,x_{m-1},y_{m-1}$,
so $L_s=\{x_s,y_s,x_{s+1}\}=C_{s+1}$ for $0\le s<m$, with subscripts on $x,y,L$ modulo $m$.

A rank inequality on $k$ sets can use the ranks of all
$2^k$ unions, and the sets themselves can be arbitrarily large. The following
observation uses only the rank and the proper-minor assertion.

\begin{corollary}\label{cor:local}
If $5k<2m+2$, then for every $X_1,\ldots,X_k\subseteq E(M_m)$ there
exist rational subspaces $W_1,\ldots,W_k$ such that
\[
 \operatorname{rk}_{M_m}\Bigl(\bigcup_{i\in S} X_i\Bigr)
 =\dim_{\Q}\Bigl(\sum_{i\in S} W_i\Bigr)
 \qquad(S\subseteq[k]).
\]
Consequently no collection of universal tests of bounded arity on
union ranks can characterize $\adm$, even among rank-five sparse paving
matroids.
\end{corollary}
\begin{proof}
Pick a basis $Y_i$ of each $X_i$. Replacing $X_i$ by $Y_i$ preserves
all union ranks, since each $X_i$ lies in the closure of $Y_i$.
The union of the $Y_i$ has size at most $5k$, so we may delete a point
outside it. Take $W_i$ to be the span of $Y_i$ in a rational representation
of this deletion. The deletion is again rank-five sparse paving and belongs to $\adm$,
hence every necessary
test on the union ranks of $k$ subsets holds for the chosen tuple of
$M_m$. For any fixed upper bound on $k$, choose $m$ large enough.
\end{proof}

A particular inequality does detect $M_m$ if the arity grows with $m$.
For a tuple of sets write $[a,b,\ldots]$ for the rank of their union at
the indicated indices. Kinser's inequality for subspace arrangements
\cite[Theorem~1, (2)]{kinser} reads
\begin{align*}
 &[1,2]+[1,3,n]+[3]+\sum_{t=4}^n\bigl([t]+[2,t-1,t]\bigr)\\
 &\hspace{10mm}\le [1,3]+[1,n]+[2,3]+\sum_{t=4}^n\bigl([2,t]+[t-1,t]\bigr).
\end{align*}
Take $n=m+2$ and the tuple
$\{x_0\},\{i,j\},L_0,\ldots,L_{m-1}$.
The rank $[1,3,n]$ is five because the omitted link $B_m=L_{m-1}\cup L_0$ is a
basis. Each $[2,t-1,t]$ is five, whereas $[2,t]$ and $[t-1,t]$ are four.
The two sides are $3+5+3m+5(m-1)=8m+3$ and
$3+3+4m+4(m-1)=8m+2$, respectively. This explains the failure of
representability over every field. The exchange proof gives the distinct
conclusion that even an arbitrary positive SOS-Rayleigh weighting is
impossible.

\section{The V\'amos obstruction on eight sets}\label{sec:supports}

The zero-exchange test also applies without the minimality argument of
Theorem~\ref{main:rank}. We first isolate the six triples used later in the
distance estimates, then give the sparse paving consequence.

\begin{proposition}\label{prop:eight}
Suppose $f\ge0$ is zero outside $\V$ and positive on each of
\begin{equation}\label{eq:eight}
 1578,\quad1478,\quad1348,\quad1346,\quad1456,\quad1567,\quad1257,\quad5678.
\end{equation}
Then $f\notin\K_{[8]}$ and $\Delta_{12}P_f$ is not a sum of squares.
\end{proposition}
\begin{proof}
For $i=1,j=2$, consider $S_0,\ldots,S_5$ as in Table~\ref{tab:six}.
The first six entries in \eqref{eq:eight} make all $a_k$ positive.
Each step has $H=0$, whereas the closing distance squared would be
\[
          \frac{f(1257)f(5678)}{f(1578)f(1567)}>0.
\]
Apply Corollary~\ref{cor:zero}.
\end{proof}

\begin{table}[ht]
\caption{Five zero exchanges and the closing pair. The bold entries are
the five members of $\mathcal F$.}\label{tab:six}
\centering
\begin{tabular}{@{}cccccc@{}}
\toprule
Pair & $S$ & $T$ & $R$ & $ijR$ & $U$\\
\midrule
$0,1$ &578&478&78&\textbf{1278}&4578\\
$1,2$ &478&348&48&1248&\textbf{3478}\\
$2,3$ &348&346&34&\textbf{1234}&3468\\
$3,4$ &346&456&46&1246&\textbf{3456}\\
$4,5$ &456&567&56&\textbf{1256}&4567\\
\midrule
$0,5$ &578&567&57&1257&5678\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:pad}
Let $f$ have support equal to the bases of a rank-$d$ sparse paving
matroid. Suppose there are four disjoint pairs, disjoint also from a set
$K$ of size $d-4$, such that exactly five of the six unions of two pairs
with $K$ are nonbases. Then $f\notin\mathcal K_E$.
\end{proposition}
\begin{proof}
Label the pairs $12,34,56,78$, choosing $K5678$ to be a basis. Adjoin
$K$ to every triple in the table. The first seven sets in
\eqref{eq:eight}, padded by $K$, are bases because each differs by a
single exchange from a stipulated nonbasis. For example, $K1578$ differs
from $K1278$ and $K1257$ differs from $K1256$. The eighth is a basis
by assumption. Apply Corollary~\ref{cor:zero} to this padded walk.
\end{proof}

By \cite[Corollary~3.2]{nvp} this forces Ingleton's inequality for sparse
paving supports of homogeneous circuit limits.

\section{A rank-two separation}\label{sec:pentagon}

We now turn from supports to the actual weights. A path coordinate in Lemma~\ref{lem:gram} is a nonnegative real number.
In rank two this constraint can be tested on a matrix determined entirely
by the pair weights. For a symmetric matrix $C$, say that $C$ is
\emph{copositive} if $z^\top C z\ge0$ whenever $z$ is entrywise
nonnegative. Write $\langle C,K\rangle=\sum_{x,y} C_{xy}K_{xy}$.

\begin{proposition}\label{prop:cop}
Suppose $f\in\mathcal K_E$ vanishes outside the two-element sets. Put
$w_{xy}=f(\{x,y\})$ for $x\ne y$ and $w_{xx}=0$. For distinct $i,j$ let
\begin{equation}\label{eq:matrix}
 K^{ij}_{xy}=\tfrac12(w_{ix}w_{jy}+w_{iy}w_{jx}-w_{ij}w_{xy}),
 \qquad x,y\in E\setminus\{i,j\}.
\end{equation}
Then $\langle C,K^{ij}\rangle\ge0$ for every copositive matrix $C$.
\end{proposition}
\begin{proof}
Take a sequence of scaled circuit signatures tending to $f$. At each
step form the path Gram matrix on singleton sets, scaling the vectors by
the same scalar as the signature. Its pairing with $C$ is nonnegative:
each path contributes $z^\top C z$ for a nonnegative vector $z$.
By \eqref{eq:diag} the diagonal entries tend to $w_{ix}w_{jx}$. For
$x\ne y$ the two singletons are adjacent, with $R=\varnothing$ and
$U=\{x,y\}$. All the error products $L,M,N$ tend to zero, so
\eqref{eq:switch} gives exactly \eqref{eq:matrix} in the limit. Pass to
the limit in the finite pairing.
\end{proof}

By standard cone duality \cite{horn}, the condition in
Proposition~\ref{prop:cop} says that $K^{ij}$ is \emph{completely positive},
that is, a sum of outer products of nonnegative vectors. We use only the
stated inequality. For $P(z)=\sum_{x<y}w_{xy}z_xz_y$, direct expansion
gives $\Delta_{ij}P=z^\top K^{ij}z$ on the remaining variables. Thus
positive semidefiniteness of $K^{ij}$ is exactly the sum-of-squares test
for this difference. We use the five-cycle Horn matrix, a standard separator for the two
cones \cite{horn,lp}. The point here is to realize a violation in one
Rayleigh matrix while meeting the semidefinite and winding conditions
on \emph{all} choices of labels. The quartet product inequalities below
are the $T_1$ inequalities of \cite[Section~4]{bhkl}; their rank-two
inertia test concerns positive semidefiniteness. In our example even
that test holds.

\subsection*{The weights}
Let $E=\{I,J\}\sqcup X$, with $X$ partitioned into five cells of sizes
$(2,2,2,1,1)$ in cyclic order. Two distinct labels in $X$ are neighbors
if their cells are consecutive on the cycle. Put the following weights
on pairs and zero on every other set:
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Type of pair & Number & Weight & Total\\
\midrule
Meets $\{I,J\}$                   & 17 & 100 & 1700\\
Same cell                         &  3 & 150 &  450\\
Consecutive cells                 & 13 & 124 & 1612\\
Distinct nonconsecutive cells      & 12 & 198 & 2376\\
\midrule
All pairs                         & 45 &     & 6138\\
\bottomrule
\end{tabular}
\end{center}
Write $w$ for this function and $q=w/6138$. We verify the assertions of
Theorem~\ref{main:ten} before normalizing.

\subsection*{Even-windability}
For four distinct labels let $p_M$ be the product of the two weights
in pairing $M$. These three products satisfy the strict triangle
inequalities. When the four labels include $I$ or $J$, factor $100$
out of each product and use $198<2\cdot100$. If two ordinary labels
share a cell, exchanging them leaves the two crossing products equal.
The remaining product is at most $150\cdot198<2\cdot124^2$. Finally,
four distinct cells induce a path on four vertices. The products are
$124^2$, $124\cdot198$ and $198^2$, and the largest is less than the sum
of the other two.

For intersecting two-sets put the full product on the unique pairing
of their difference, possibly empty. For disjoint two-sets put
$P_0=\{S,T\}$ and assign zero to $P_0$. Give each crossing pairing $M$
the summand
\[
             \frac{p_{P_0}+p_N-p_M}{2},
\]
where $N$ is the third pairing. The two summands are positive and sum to
$p_{P_0}$. Toggling a block of $M$ interchanges $P_0$ and $N$ and preserves
the summand. Give all other inputs zero summands. Since the positive cases
are preserved by involutions, the zero cases are preserved as well. This
proves even-windability. The strict triangles give the positive off-diagonal entries in
\eqref{eq:matrix}; the diagonal entries are products of positive weights.
By Cai and Liu~\cite[Theorem~15]{cailiu}, the product inequalities also
imply exact realizability on any four labels when all the other labels
are pinned to zero. The obstruction is to a common realization.

\subsection*{Simultaneous Rayleigh inequalities}
At the pair $I,J$, the matrix $K=K^{IJ}$ has diagonal $10000$, entries
$2500$ between distinct members of one cell, $3800$ between neighbors
and $100$ otherwise. We exhibit a positive rational combination of squares. For a vector
$z\in\R^X$ let $s_b$ be the sum of its coordinates in cell $b$ and $d_b$
their difference, taking $d_b=s_b$ for a singleton. Use subscripts
modulo five and put
\[
 t_b=3s_b+s_{b-1}+s_{b+1}-2s_{b-2}-2s_{b+2}.
\]
Then
\begin{equation}\label{eq:pentagram}
 \frac{21}{100}z^\top K z=
 67\sum_{x\in X}z_x^2+754\sum_b d_b^2+
 576\Big(\sum_b s_b\Big)^2+37\sum_b t_b^2.
\end{equation}
Indeed the columns of the map $s\mapsto t$ have squared length $19$
and inner products $6$ and $-15$ at cyclic distances one and two.
The contrasts contribute $1$ on the diagonal, $-1$ for a pair in the
same cell and zero between cells. These four entries verify the identity.

To transfer the test to any pair, use all ten variables, set
$P=P_w$ and let $R_i(z)=\sum_x w_{ix}z_x$. The Rayleigh difference at
$i,j$ is $R_i(z)R_j(z)-w_{ij}P(z)$. It does not involve $z_i,z_j$.
By \eqref{eq:pentagram}, $P\le0$ on $R_I=0$. This holds also on
$R_i=0$: if $i\ne I$, change $z_i$ by $-R_I(z)/w_{Ii}$. This makes
$R_I$ zero without changing $P$, since $R_i(z)=0$. Now for arbitrary
$z$ and $i\ne j$ change $z_j$ by $-R_i(z)/w_{ij}$. The resulting point
lies on $R_i=0$, so
\[
                   P(z)-R_i(z)R_j(z)/w_{ij}\le0.
\]
Every Rayleigh difference is therefore a positive semidefinite quadratic
form and hence a sum of squares of real linear forms.

\subsection*{A separating matrix}
Let $C_{xy}=-1$ for neighbors and $C_{xy}=1$ otherwise, including on
the diagonal. This repeats rows and columns of the Horn matrix. To prove
copositivity directly, take $g\ge0$, set $r=Cg$ and minimize $r_x$ over
$x\in X$. For a non-neighbor $y$, $r_y\ge r_x$. For a neighbor $y$
the two neighborhoods are disjoint, so rows $x,y$ of $C$ have entrywise
nonnegative sum and $r_y\ge-r_x$. Thus $r_y\ge C_{xy}r_x$ for all $y$.
Multiplying by $g_y$ and summing gives $g^\top Cg\ge r_x^2\ge0$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main:ten}]
Counting ordered pairs gives
\[
 \langle C,K\rangle
 =8\cdot10000+2(3\cdot2500-13\cdot3800+12\cdot100)=-1400.
\]
Normalizing divides the pairing, the winding summands and the Rayleigh
differences by $6138^2$. The pairing is still negative, contradicting
Proposition~\ref{prop:cop}.
\end{proof}

\section{Grouped terminals and the top Newton polytope}\label{grp:section}

On a fixed graph Ercan lifts a sequence of count laws to laws on the
individual terminals \cite[proof of Theorem~4.1]{ercan}. Here the number
of terminals may grow. We mark one occurrence of a label and sum
over its possible locations. Deleting the resulting path leaves a pair
of matchings on a common graph. We show that the corresponding kernels
admit the same decomposition after taking limits, so that we can repeat
the operation.

\subsection*{Marked paths}
Use four labels $A,B,C,D$ and write $e_i$ for a unit count. Regard the
coefficients of a grouped polynomial as a function on $\mathbb N^4$.
Write $F\otimes F$ for the kernel $(p,q)\mapsto F(p)F(q)$, and let
\[
 \mathcal H=\overline{\operatorname{cone}\{F\otimes F:F\in\mathcal G_4\}},
\]
where the cone consists of finite nonnegative linear combinations and the
closure is coefficientwise. Each kernel in $\mathcal H$ is symmetric,
entrywise nonnegative and positive semidefinite on every finite set of
counts. If $F\in\overline{\mathcal G_4}$ then $F\otimes F\in\mathcal H$
by continuity. Set any entry with a negative index equal to zero.

\begin{lemma}[Marking an occurrence]\label{grp:mark}
For $K\in\mathcal H$ there exist kernels $S_i,B_{ij},R_{ij}\in\mathcal H$
with $B_{ij}=B_{ji}$ and $R_{ij}=R_{ji}$ such that, for all $i,p,q$,
\begin{equation}\label{grp:row}
 p_i K(p,q)=S_i(p-e_i,q)+\sum_j B_{ij}(p-e_i-e_j,q)
                    +\sum_j R_{ij}(p-e_i,q-e_j).
\end{equation}
\end{lemma}
\begin{proof}
First let $F$ be an unscaled grouped signature and $K=F\otimes F$.
In a red and a blue matching of counts $p,q$, mark one of the $p_i$ red
outgoing edges labeled $i$. At its incident vertex inspect the blue
matching. If this vertex is unmatched in blue, stop and include its
fugacity. If it uses a blue outgoing edge, stop at that edge. Otherwise
follow its blue internal edge and inspect the red matching at the next
vertex. Continue alternating. Each step visits a fresh vertex, since the
vertices already left have both colors accounted for.

A stop at an unmatched vertex contributes to $S_i$. An outgoing end
labeled $j$ contributes to $B_{ij}$ if red and to $R_{ij}$ if blue.
These cases have respectively odd and even numbers of internal edges;
the latter includes zero, even if both matchings use the very same
outgoing edge. In that case its weight occurs twice in the product. Once the marked path is fixed, delete all its vertices.
The two remaining matchings have counts reduced as in \eqref{grp:row}.
Conversely, any two such matchings on the remaining graph complete the
path uniquely. Each path thus contributes the outer product of the
remaining signature with itself, multiplied by all edge weights along
the path and, for an unmatched end, the fugacity of its vertex.
Reversing an outgoing-to-outgoing path, interchanging its colors if
necessary to start in red, preserves the weight, parity and deleted set.
This proves both label symmetries. Scaling and addition give the result
for finite conic combinations.

For closure, each residual entry at $(r,s)$ is bounded by the left side
of \eqref{grp:row} at the corresponding pair
\[
 (r+e_i,s),\qquad(r+e_i+e_j,s),\qquad(r+e_i,s+e_j),
\]
respectively. Write each entry as its bound times a number in $[0,1]$,
arbitrary if the bound is zero. These ratios range over a compact
product of intervals. In the variables $K$ and the ratios, the entries
are continuous, so membership of all kernels in $\mathcal H$, the two
symmetries and \eqref{grp:row} are closed conditions. Projecting away
the compact factor gives a closed set of kernels $K$. Since it contains
the generating cone, it contains $\mathcal H$.
\end{proof}

\subsection*{Restoring deleted labels}
Write $|p|=\sum_i p_i$. Suppose $F\ge0$ is supported in degrees at
most $N$, and $K\in\mathcal H$
has the following property for offsets $P,Q\in\mathbb N^4$:
\begin{equation}\label{grp:restore}
 K(r,s)>0\quad\Longrightarrow\quad F(r+P)F(s+Q)>0.
\end{equation}
Given a decomposition as in Lemma~\ref{grp:mark}, write
$L_{ij}(p,q)=R_{ij}(p-e_i,q-e_j)$ for the weight of links from a red
$i$ to a blue $j$.

\begin{lemma}\label{grp:transfer}
Each $R_{ij}$ satisfies \eqref{grp:restore} with offsets $P+e_i,Q+e_j$.
If $|p+P|=|q+Q|=N$, then
\begin{equation}\label{grp:margins}
 \sum_j L_{ij}(p,q)=p_i K(p,q),\qquad L_{ij}(p,q)\le q_j K(p,q).
\end{equation}
Moreover, if $L_{ij}(p,q)>0$, both
$p+P-e_i+e_j$ and $q+Q-e_j+e_i$ belong to the support of $F$.
\end{lemma}
\begin{proof}
By \eqref{grp:row}, $R_{ij}(r,s)>0$ implies $K(r+e_i,s+e_j)>0$.
This proves the first assertion. If $L_{ij}(p,q)>0$ then
$R_{ji}(p-e_i,q-e_j)>0$ by label symmetry. Restoring with the labels
interchanged gives the asserted exchange. Also
$L_{ij}(p,q)=L_{ji}(q,p)$, giving the upper bound by \eqref{grp:row}.

If $S_i(p-e_i,q)>0$, symmetry of $S_i$ and \eqref{grp:row} give
$K(q+e_i,p-e_i)>0$. By symmetry of $K$ and \eqref{grp:restore},
$F(q+Q+e_i)>0$, contrary to the degree bound. The same argument for
$B_{ij}(p-e_i-e_j,q)>0$ gives $F(q+Q+e_i+e_j)>0$. Only the last sum
in \eqref{grp:row} remains.
\end{proof}

\subsection*{Eight top coefficients}
Fix $v\in\mathbb N^4$ and an integer $m\ge1$. Set $N=|v|+4m$ and write
$[abcd]=v+m(a,b,c,d)$ in the order $A,B,C,D$. Define
\begin{equation}\label{grp:points}
\begin{aligned}
 x&=[0022],\qquad y=[2011],\\
 (u_0,\ldots,u_5)&=([1012],[1102],[1201],[1210],[1120],[1021]).
\end{aligned}
\end{equation}

\begin{proposition}\label{grp:pattern}
Let $F\ge0$ be supported in degrees at most $N$ and positive at the eight
counts in \eqref{grp:points}. Suppose each supported count of degree $N$
is of the form $v+w$ with
\begin{equation}\label{grp:bounds}
 0\le w_i\le 2m,\qquad w_i+w_j\le 3m
 \quad(ij=AB,AC,AD,BC,BD).
\end{equation}
Then $F\notin\overline{\mathcal G_4}$.
\end{proposition}
\begin{proof}
Suppose otherwise. Start with $K_0=F\otimes F\in\mathcal H$ and offsets
zero. Choose a decomposition by Lemma~\ref{grp:mark}.

\emph{Saturation.} Consider consecutive counts $u_t,u_{t+1}$. After
subtracting $v$, the coordinate equal to $2m$ at each of the six counts
is, in order, $D,D,B,B,C,C$. Their $A$-coordinates are all $m$.
A positive $L_{Aj}(u_t,u_{t+1})$ with $j\ne A$ would make the second
count gain one $A$ in the exchange of Lemma~\ref{grp:transfer}. It must
lose one unit of its $2m$ coordinate, since the pair bound with $A$ is
tight. But the first count cannot gain that unit: either the same
coordinate is already at $2m$, or the two different coordinates form
$BD$ or $BC$, whose sum in the first count is already $3m$.

Put $a=v_A+m$. The matrix
\[
 M_{st}=\frac{R_{AA}(u_s-e_A,u_t-e_A)}{F(u_s)F(u_t)}
 \qquad(0\le s,t\le5)
\]
is positive semidefinite. By \eqref{grp:margins}, its diagonal entries
are at most $a$ and $M_{t,t+1}=a$. In a Gram representation the squared
distance between consecutive vectors is at most $a+a-2a=0$. All six
vectors agree, so $M_{05}=a$. This exhausts the $A$ row at $(u_0,u_5)$,
forcing
\begin{equation}\label{grp:zero}
 R_{AC}(u_0-e_A,u_5-e_C)=0.
\end{equation}

\emph{Opposite orientations.} For $0\le k<m$ decompose $K_k$ (using the
chosen decomposition at $k=0$) and take
$K_{k+1}=R^{(k)}_{CA}=R^{(k)}_{AC}$. By Lemma~\ref{grp:transfer},
$K_k$ satisfies \eqref{grp:restore} with offsets $ke_C,ke_A$. We claim
\begin{align}
 K_k(x-ke_C,y-ke_A)&>0 &&(0\le k\le m),\label{grp:positive}\\
 K_k(u_0-ke_A,u_5-ke_C)&=0 &&(1\le k\le m).\label{grp:negative}
\end{align}
Indeed, \eqref{grp:positive} holds initially. At $p=x-ke_C$, $q=y-ke_A$
the restored counts are $x,y$. A positive link from $C$ can go only to
$C$ or $A$: a link to $B$ would lower $y_B$ below $v_B$, and one to $D$
would raise $x_D$ above $v_D+2m$. Since $p_C-q_C=m-k>0$ for $k<m$,
\eqref{grp:margins} gives
\[
 K_{k+1}(p-e_C,q-e_A)=L^{(k)}_{CA}(p,q)
 \ge (m-k)K_k(p,q)>0.
\]
This proves \eqref{grp:positive} by induction. In the other orientation
\eqref{grp:zero} gives \eqref{grp:negative} at $k=1$. To propagate this
zero, put $r=u_0-ke_A$ and $s=u_5-ke_C$. For $1\le k<m$, \eqref{grp:row}
gives
\[
 0\le K_{k+1}(r-e_A,s-e_C)=L^{(k)}_{AC}(r,s)\le r_A K_k(r,s)=0.
\]
At $k=m$ the arguments in \eqref{grp:positive} and \eqref{grp:negative}
coincide, since
$x-u_0=m(e_C-e_A)$ and $y-u_5=m(e_A-e_C)$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:grouped}]
In four variables the hypothesis gives $\Nw(T_{\max})=v+m\Nw(h)$,
hence $\deg T=|v|+4m$. Each block has size two, and the five unions of two blocks
other than $C\cup D$ are precisely the forbidden four-sets. Thus the
exponents of $h$ satisfy \eqref{grp:bounds} for $v=0,m=1$. By convexity
and dilation, every point $v+w$ of the prescribed polytope satisfies
\eqref{grp:bounds}. The eight points of \eqref{grp:points} lie in it:
before translation and dilation, $x$ comes from the basis $C\cup D$,
and each of the other counts has multiplicities $2,1,1,0$ in some order,
so comes from a basis as well.

All eight are vertices. In coordinates $w$ the two equalities
$w_C=w_D=2m$ determine $x$ by the degree and nonnegativity. At each
other point let $i$ be the coordinate at $2m$, $k$ the one at zero, and
choose $j=C$ for $y$ and $j=A$ for the six $u_t$. The supporting
equalities $w_i=2m$, $w_k=0$, $w_i+w_j=3m$ and the degree determine the
point uniquely. Thus the target has a positive coefficient at each of
these vertices. Proposition~\ref{grp:pattern} applies.

In eight variables let $\pi$ sum the coordinates in pairs $12,34,56,78$.
Identification sends an array $F$ to $u\mapsto\sum_{\pi p=u}F(p)$.
Each fibre is finite, so this operation is coefficientwise continuous.
It sends $\mathcal G_8$ into $\mathcal G_4$ by relabeling terminals.
It preserves degree and, by nonnegativity, takes the top support to its
image under $\pi$. Taking convex hulls commutes with this linear map.
Since $p_V$ specializes to $h$, the resulting top Newton polytope is the
four-variable one with shift $\pi v$. This proves exclusion also in eight
variables.

Arbitrary positive reweighting of the coefficients leaves these hypotheses
unchanged. In particular, giving the bases positive weights before taking
powers does not change the support. At a fixed positive field $z$ the
target count law is a positive reweighting, with multiplier $z^u/T(z)$
at $u$. For a circuit the same operation rescales outgoing weights and
normalizes the whole signature, giving an element of $\mathcal G_r$.
By coefficientwise exclusion, a neighborhood of the target law specified
by finitely many coefficient tolerances misses $\mathcal G_r$. The
smallest of those positive tolerances bounds the total variation distance
from below, since a singleton is an event. This bound may depend on the
target and the field, but not on graph size or terminal multiplicities.
\end{proof}

\section{The distance to the V\'amos law}\label{bd:section}

The walk in Table~\ref{tab:six} has adjacent endpoints. For the distance
bound we instead compare complementary triples. By switching at one label
we obtain a lower bound on the sum of $Q$ over ten complementary pairs.
Short walks give an upper bound on the contribution of six of them.

Write $A=12$, $B=34$, $C=56$, $D=78$, with juxtaposition denoting union.
Use $i=1$, $j=2$ and write $\bar S=BCD\setminus S$. For a nonnegative
multiple $f$ of a signature, multiply each matching weight and each path vector by the same
scalar.
Put
\[
 x=f(AB),\qquad y=f(CD),\qquad
 u=f(AC)+f(AD),\qquad v=f(BC)+f(BD).
\]
Write $e=\sum_{X\in\V}(f(X)-1)_+$ and $s=\sum_{|X|\ne4}f(X)$,
where $z_+=\max\{z,0\}$.
The masses below and above size four have product at most $s^2/4$.
By the \emph{deficit} on a list of bases we mean the sum of
$(1-f(X))_+$ over the list.

A pair $R\subset BCD$ is mixed if it meets two blocks. Let $\delta$ be
the deficit on the 24 bases $AR,\bar R$ for the twelve mixed pairs.
A triple in $BCD$ is transversal if it meets all three blocks.
Write $\mathcal N$ for the twelve nontransversal triples and $\eta$
for the deficit on the 24 bases $iS,jS$ with $S\in\mathcal N$.
The two lists are disjoint, since the second uses exactly one label of $A$.
For arbitrary triples in $BCD$ set
\[
 Q_{ST}=a_S b_T+a_T b_S-2G_{ST},\qquad
 F=\sum_{\{S,\bar S\}:\, S\in\mathcal N} Q_{S,\bar S},
\]
where each unordered pair is counted once.

\begin{lemma}\label{bd:charge}
We have $12-\delta+xy\le 8+e+e^2/4+F+s^2/4$.
\end{lemma}
\begin{proof}
Start with all red and blue matchings of boundaries $(AR,\bar R)$,
where $R$ is mixed or $R=B$. Their total product weight is at least
$12-\delta+xy$, since each mixed product loses at most the sum of its
two deficits. Switch the path from $j$. This preserves product weight
and is injective across all thirteen choices of $R$: switching back
recovers both matchings and hence $R$.

If the other endpoint is internal or red, the new red boundary has size
three or two, respectively, and the blue boundary is its complement
in $[8]$. These outputs cost at most $s^2/4$ in total. A blue endpoint
$z\in\bar R$ gives boundaries $(iS,j\bar S)$ with $S=Rz$, and the path
from $j$ misses $i$. Summing both orientations therefore costs at most
$Q_{S,\bar S}$ per complementary pair. For the four transversal pairs
drop the nonnegative kernel terms. The eight remaining products use
sixteen distinct bases. Sum $(f(X)-1)_+$ separately over those containing
$i$ and those containing $j$, obtaining $e_i+e_j\le e$. Expanding the
products after raising each factor below one to one gives the upper bound
$8+e_i+e_j+e_i e_j\le 8+e+e^2/4$. The other six pairs contribute at most $F$.
\end{proof}

\begin{lemma}\label{bd:energy}
For $(m,n)=(2,4)$ or $(3,3)$ put $h=2n+3m-1$. Then
\begin{equation}\label{bd:upperF}
 F\le (1+e)(6mx+2nu+4nv)
       +\frac{6m+12n+1}{4}s^2+\frac h4(\eta+e)^2.
\end{equation}
\end{lemma}
\begin{proof}
Write $X[Y]=\{Xz:z\in Y\}$. Order the six classes of $\mathcal N$ as
\[
 C[D],\quad C[B],\quad B[C],\quad B[D],\quad D[B],\quad D[C].
\]
For $1\le a\le5$, join each triple of class $a$ to both triples of class $a+1$. These are exchanges.
Complementation pairs class $a$ with class $a+3$ for $a=1,2,3$.
For each complementary pair average over the four walks through the two
intervening classes. Give the middle link of the six classes (between
classes 3 and 4) weight $m$ and all others weight $n$. Each walk crosses
that link once. Since $1/m+2/n=1$, weighted Cauchy--Schwarz bounds the
squared distance of its endpoints by the weighted sum of squared steps.

For a function $J$ of an unordered pair let $P(J)$ denote its sum on the
six complementary pairs and $W(J)$ the corresponding sum of averaged
weighted steps. The coefficients in $W$ are as follows:
\[
\begin{array}{c|ccccc}
 \text{classes} & 1,2 & 2,3 & 3,4 & 4,5 & 5,6\\
 \text{weight per edge} & n/2 & n & 3m/2 & n & n/2\\
 \text{forbidden set in } H & AC & BC & AB & BD & AD
\end{array}
\]
Indeed, the five links occur for $1,2,3,2,1$ choices of $a$, respectively.
For each such $a$ the two endpoint pairs together distribute weight
uniformly over the four edges of the link, since each interior choice
is independent and uniform. The last row follows by taking intersections
and unions. In every case the other factor in $H$ is a basis entry, so
$W(H)\le(1+e)(6mx+2nu+4nv)$ and $W(1)=6m+12n$.

Put $J_{ST}=(a_S-a_T)(b_S-b_T)$, $Z_{ST}=\norm{v_S-v_T}^2$ and
$g_S=a_Sb_S-G_{SS}$. Expanding gives $Q_{ST}+J_{ST}=Z_{ST}+g_S+g_T$.
By \eqref{eq:diag}, $\sum_{S\in\mathcal N}g_S\le s^2/4$, since each
$f(S)f(AS)$ pairs a distinct lower entry with an upper entry.
On each step \eqref{eq:sandwich} gives $Z\le J+H+L+N$, where
$L+N\le s^2/4$ by the same argument with lower sets $S\cap T,S,T$.
Thus $P(Z)\le W(Z)$ yields
\[
 F\le W(H)+(W(1)+1)s^2/4+W(J)-P(J).
\]

The last difference is $\alpha^\top\Lambda\beta$, with
$\alpha_S=a_S-1$, $\beta_S=b_S-1$ on $\mathcal N$. Here $\Lambda$ is
the Laplacian with the weights in the table and weight $-1$ on each
complementary pair: an edge $ST$ of weight $w$ adds $w$ to each endpoint
diagonal and $-w$ to both cross entries. The diagonal values in class
order are
\[
 n-1,\quad 3n-1,\quad 2n+3m-1,\quad 2n+3m-1,\quad 3n-1,\quad n-1.
\]
All entries have absolute value at most $h$ ($13$ or $14$). Since
$\norm{\alpha}_1+\norm{\beta}_1\le\eta+e$, we get
$W(J)-P(J)\le h\norm{\alpha}_1\norm{\beta}_1\le h(\eta+e)^2/4$,
which proves \eqref{bd:upperF}.
\end{proof}

\begin{proposition}\label{bd:lower}
Every probability law $p\in\mathcal K_{[8]}$ satisfies $\tv(p,\nu)>1/208$.
\end{proposition}
\begin{proof}
Eliminate $F$ between Lemmas~\ref{bd:charge} and~\ref{bd:energy}. Both
resulting inequalities involve only continuous functions of $f$ and
therefore hold on $\mathcal K_{[8]}$. Set $f=65p$, $q=x+u+v$ and
$t=65\tv(p,\nu)$. The positive and negative parts of $f-\mathbf1_{\V}$
each have mass $t$. Hence
\[
 t=q+e+s,\qquad \delta+\eta\le t,\qquad y\ge 1-t.
\]
Suppose $t\le65/208=5/16$. We use the term $xy$ to allow a larger coefficient
of $x$ in exchange for smaller coefficients of $u$ and $v$.
Take the two bounds in the proportions $1-\lambda$
and $\lambda$ with $\lambda=3/40$, in the order stated. With
$c=(13+\lambda)/4$ and
$K=(1-\lambda)(12x+8u+16v)+\lambda(18x+6u+12v)$ this gives
\[
 4+xy\le (1+e)K+\delta+e+e^2/4+\tfrac{31}{2}s^2+c(\eta+e)^2,
\]
using $6m+12n\le60$. Now average with the inequality obtained by
interchanging $A$ and $B$. This relabeling preserves $\V$ and the
circuit class, swaps $u,v$ and leaves $x,y,e,s,t$ unchanged.
The mean of $K$ is $kq+9\lambda x$, where $k=12-3\lambda$. It is at most
$13q$, and $9\lambda\le 1-t\le y$. Thus the mean of $(1+e)K-xy$ is
at most $kq+13eq$.

The deficits may differ between the two orientations. In each,
$\delta+c\eta^2\le\max\{t,ct^2\}$ by convexity of $t-\eta+c\eta^2$
on $[0,t]$. Also
\[
 1+e/4+c(2\eta+e)+13q\le 1+(1/4+3c+13)\,5/16<11,
 \qquad (31/2)s\le5.
\]
Thus the averaged inequality implies
\[
 4\le kq+11e+5s+\max\{t,ct^2\}
 \le kt+\max\{t,ct^2\}\le \frac{32759}{8192}<4.\qedhere
\]
\end{proof}

\begin{proposition}\label{bd:upper}
A circuit on twenty vertices has law $p$ with
$\tv(p,\nu)=(2\sqrt{46}-11)/65$.
\end{proposition}
\begin{proof}
Put $r=(\sqrt{46}-5)/2\in(1/2,1)$. Take vertices $t_\ell,u_\ell$ for
$\ell\in[8]$ and four more vertices $X,Y,Z,W$. At each $t_\ell$ put the
outgoing edge $\ell$ and the edge $t_\ell u_\ell$, both of weight one.
Add $t_2u_1,t_4u_3$ of weight $1-r$. Encode the edges from $u_\ell$ to
the four remaining vertices by a linear form, with coefficients equal
to edge weights. In order $\ell=1,\ldots,8$ the forms are
\[
 rP,P,rQ,Q,R,R,T,T,\qquad
 P=X+W,\quad Q=Y+Z,\quad R=rX+Y,\quad T=Z+rW.
\]
There are no other edges, and all fugacities are zero.

For a boundary with counts $(a,b,c,d)$ in $A,B,C,D$, its signature is
\[
 r^{\mathbf1_{a=2}+\mathbf1_{b=2}}
 [XYZW]\,P^aQ^bR^cT^d.
\]
Indeed, first cover the $t$ vertices. With one outgoing edge in $A$,
the remaining form is $P$ if label 2 is used, and $rP+(1-r)P=P$ if
label 1 is used. With zero or two it is $1$ or $rP^2$. The same argument
applies to $B$; $C,D$ have no cross edges. Extracting the coefficient
uses each remaining vertex once and forces $a+b+c+d=4$.

Divide the signature by $2r$ to obtain $g$. With all counts one, the two
terms contributing to $[XYZW]PQRT$ each have weight $r$, so $g=1$.
With two doubled blocks, $g=2r$ on $AB,CD$ and zero otherwise. With one
doubled block its two forms must use both of its neighbors. Expanding
the other two forms on the remaining vertices gives
\[
\begin{array}{c|cccc}
 \text{doubled}\backslash\text{omitted}&A&B&C&D\\ \hline
 A&-&1&1&1\\
 B&r^2&-&r&r\\
 C&r&1&-&1\\
 D&r&1&1&-
\end{array}
\]
Each off-diagonal entry represents four boundaries. In all, $g$ takes
the values $1,r,r^2,2r$ on $44,16,4,2$ sets, respectively, and vanishes
elsewhere. Thus $\sum g=44+20r+4r^2=65$, since $4r^2+20r=21$. Only $AB$ and $CD$ contribute positive excess over
$\mathbf1_{\V}$, the former by $2r$ and the latter by $2r-1$. The law
$g/65$ therefore has the stated distance $(4r-1)/65$.
\end{proof}

The closure of $\mathcal C_{[8]}$ is compact and consists of probability
laws in $\mathcal K_{[8]}$. The continuous distance to $\nu$ attains its
minimum there. Applying Proposition~\ref{bd:lower} at this minimum and
using Proposition~\ref{bd:upper} proves the single-copy assertion of
Theorem~\ref{main:distance}.

\section{Repeated blocks}\label{rep:section}

For laws on a common finite set, write
$\rho(p,q)=\sum_x\sqrt{p(x)q(x)}$ for their Hellinger affinity.
To bound this quantity on one block we return to the six triples
$S_0,\ldots,S_5$ with $i=1$, $j=2$, and measure errors in the square
roots of the entries.

\begin{lemma}\label{rep:one}
Every $f\in\mathcal K_{[8]}$ satisfies
\[
 \sum_{X\subseteq[8]}\bigl(\sqrt{f(X)}-\mathbf1_{\V}(X)\bigr)^2
 \ge \frac{2}{15}.
\]
In particular, every law $p\in\mathcal K_{[8]}$ satisfies
$\rho(p,\nu)^2\le 973/975$.
\end{lemma}
\begin{proof}
Put $A_t=1S_t$, $X_*=1257$, $Y_*=5678$ and $H_*=H_{05}=f(X_*)f(Y_*)$.
For each step $(t,t+1)$ the product $H_{t,t+1}$ has one factor indexed
by a member of $\F$. The other is indexed by $Y_t$, where
\[
 (Y_0,\ldots,Y_4)=(4578,1248,3468,1246,4567).
\]
Let $\mathcal P=\{A_0,\ldots,A_5,X_*,Y_0,\ldots,Y_4\}$,
$m=\sum_{X\notin\V} f(X)$, $\epsilon_X=|\sqrt{f(X)}-1|$ and
$D_{\mathcal P}=\sum_{X\in\mathcal P}\epsilon_X^2$. We claim that
\begin{equation}\label{rep:root}
 1\le \sqrt{5m}+\epsilon_{Y_*}+\sqrt{6D_{\mathcal P}}.
\end{equation}
Suppose instead that $d=1-\epsilon_{Y_*}-\sqrt{6D_{\mathcal P}}>\sqrt{5m}$.
Then $f$ is positive on $\mathcal P\cup\{Y_*\}$, and each entry outside
$\V$ is at most $m<1/5$. For $I,J\subseteq\mathcal P$ with
$|I\cup J|\le6$ we have
\begin{equation}\label{rep:ratio}
 d^2\prod_{X\in J} f(X)\le f(Y_*)\prod_{X\in I} f(X).
\end{equation}
Indeed, in $\sqrt{f(Y_*)\prod_{X\in I} f(X)/\prod_{X\in J} f(X)}$, each
$X\in I\cup J$ contributes $\sqrt{f(X)}$, its reciprocal, or $1$ after
cancellation. All three are at least $1-\epsilon_X$, since
$1/z\ge2-z$ for $z>0$. Multiplying these nonnegative lower bounds
and including $Y_*$ gives at least
$1-\epsilon_{Y_*}-\sum_{X\in I\cup J}\epsilon_X\ge d$ by Cauchy--Schwarz.

With $a_t=f(A_t)$, $e_t=e_{S_t}$, the scales $1/a_t$ cancel every $B_{ST}$ in
\eqref{eq:certificate}, giving
\begin{equation}\label{rep:chain}
 \frac{H_*}{a_0a_5}\le
 5\sum_{t=0}^4\frac{(H+L+N)_{t,t+1}}{a_ta_{t+1}}
 +\frac{L_{05}+M_{05}}{a_0a_5}+\frac{e_0}{a_0^2}+\frac{e_5}{a_5^2}.
\end{equation}
Multiply by $W=d^2a_0a_5/H_*$, making the left side $d^2$.
Taking $I=\{X_*,A_t,A_{t+1}\}$ and
$J=\{A_0,A_5\}$ with or without $Y_t$ adjoined in \eqref{rep:ratio}
gives $W\max\{1,f(Y_t)\}\le a_ta_{t+1}$. Similarly $I=\{X_*\}$,
$J=\varnothing$ give $W\le a_0a_5$, and $I=\{X_*,A_s\}$,
$J=\{A_{5-s}\}$ give $W\le a_s^2$ for $s=0,5$.

Mark one factor in each numerator product on the right of
\eqref{rep:chain}. In each $H$ mark the member of $\F$, in each $L$
mark the intersection, and in $M_{05}$ mark $157$. In both products
of $N_{t,t+1}$ mark the five-set for even $t$ and the triple for odd $t$.
In $e_s$ mark $S_s$. These are 24 distinct sets outside $\V$: the six
intersections are distinct, and the last two rules use each $12S_t$ and
each $S_t$ once, none equal to $157$. Except for the $Y_t$, all unmarked
factors are indexed outside $\V$ and hence at most one. The bounds on
$W$ therefore give $d^2\le5m$, contradicting our assumption.

Now consider the 16 permutations obtained by swapping independently
within $12,34,56,78$. Relabeling preserves $\mathcal K_{[8]}$,
and these swaps preserve $\V$ and fix $Y_*$. The twelve members of
$\mathcal P$ have distinct intersection-size vectors with the four
pairs, precisely the permutations of $(2,1,1,0)$. Each thus has a
separate orbit of size four. Under a uniform random choice each basis
therefore occurs in the image of $\mathcal P$ with probability at most
$1/4$. Hence for some relabeling
$D_{\mathcal P}\le\tfrac14\sum_{X\in\V\setminus\{Y_*\}}\epsilon_X^2$.
Applying \eqref{rep:root} to that relabeling and using Cauchy--Schwarz yields
\[
 1\le (5+1+\tfrac32)\Bigl(m+\sum_{X\in\V}\epsilon_X^2\Bigr).
\]
Finally take $f=u^2p$ with $u=\sum_{X\in\V}\sqrt{p(X)}=
\sqrt{65}\,\rho(p,\nu)$. The squared error is then
$u^2+65-2u^2=65(1-\rho(p,\nu)^2)$, proving the assertion.
\end{proof}

\begin{proof}[Proof of the repetition bound in Theorem~\ref{main:distance}]
Let $k\ge1$ and let $p\in\mathcal K_{[k]\times[8]}$ be a law.
Write $p_r(h)$ for the mass of a history $h$ specifying the first $r$
blocks. For $r<k$, write $K$ for the occupied labels in $h$ and $T$
for the set of labels strictly after block $r+1$. For $X\subseteq[8]$,
\[
 p_{r+1}(h,X)=\sum_{U\subseteq T}
 p\bigl(K\cup(\{r+1\}\times X)\cup U\bigr).
\]
As a function of $X$ this belongs to $\mathcal K_{[8]}$. Indeed, for a
scaled signature, remove unused outgoing edges of the first $r$ blocks.
Force the edges of $K$ by extracting their weights and deleting their
incident vertices; a collision gives zero. Reattach any remaining
outgoing edges at deleted vertices to a new vertex of fugacity one,
setting their edge weights to zero.
Sum out each edge in $T$ by adding its weight to the fugacity at its
vertex and removing the edge. This accounts for precisely the alternatives
at an otherwise unmatched vertex, even for several edges there. The
displayed map is linear and continuous, so the conclusion passes to limits
without fixing the graph. Thus whenever $p_r(h)>0$, the conditional law
$p(\cdot\mid h)=p_{r+1}(h,\cdot)/p_r(h)$ belongs to $\mathcal K_{[8]}$.

Set $q_r=\nu^{\otimes r}$ and $\rho_r=\rho(p_r,q_r)$. Splitting by
histories and applying Lemma~\ref{rep:one} gives
\[
 \rho_{r+1}=\sum_{h:\,p_r(h)>0}\sqrt{p_r(h)q_r(h)}\,
 \rho\bigl(p(\cdot\mid h),\nu\bigr)
 \le\sqrt{973/975}\,\rho_r.
\]
A null history contributes zero, and $\rho_0=1$. Since
$1-\tv(p,q_k)=\sum_h\min\{p(h),q_k(h)\}\le\rho_k$, we obtain
$\tv(p,q_k)\ge1-\rho_k\ge1-(973/975)^{k/2}$.
The first marginal $p_1$ belongs to $\mathcal K_{[8]}$ by the same argument
with empty history. By the triangle inequality and Proposition~\ref{bd:lower},
$\tv(p,q_k)\ge\tv(p_1,\nu)>1/208$. Combining the estimates gives
\[
 \tv(p,\nu^{\otimes k})\ge
 \max\bigl\{1/208,\,1-(973/975)^{k/2}\bigr\}.\qedhere
\]
\end{proof}

\section{Questions and formal verification}

\subsection*{Questions}
Does $K(r,t)$ have the weak half-plane property when $r$ is odd and
$5\le r\le2t-3$? The paired construction in \eqref{eq:stable} does not
apply. Are the sizes of rank-four excluded minors for $\adm$ bounded?
The rank-four members of this family with $t\ge4$ contain a proper
V\'amos restriction. In rank two, does complete positivity of every
Rayleigh matrix suffice for approximation by matchings circuits?
Finally, what is the exact infimum in \eqref{eq:interval}?

\subsection*{Formal verification}
The accompanying Lean~4.19.0 development uses a pinned revision of
Mathlib. For two arbitrary omissions, the formal classification over
infinite fields gives an equivalence between a maximal-minor test and the path condition
on each rank-four side. The table in Theorem~\ref{main:relax} spells
out this condition in the original indices. The proper-minor theorem
uses rational columns on all independent sets. The SOS obstruction
allows sums of squares of arbitrary real polynomials. The formal proof
of stability verifies \eqref{eq:stable} directly, using a Gram bound for
elementary symmetric functions, interlacing along real lines and
polarization one variable at a time. It does not assume the hypergraph
theorem. The weakly determinantal consequence uses the published
implication cited above.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected declarations in \texttt{Vamos}\\
\midrule
Two omissions (infinite fields) & \texttt{Classification.Design.classification}\\
Negative cases (all fields) & \texttt{Classification.Design.impossible}\\
Interior single relaxation & \texttt{Classification.single\_relaxation}\\
Central Rayleigh difference & \texttt{BernsteinWalsh.sos\_polynomial\_exclusion}\\
Proper minors & \texttt{BernsteinWalsh.rational\_proper}\\
Rank comparison & \texttt{Ingleton.rank\_transfer}\\
Stable weighting & \texttt{Stability.doubled\_whpp}\\
Theorem~\ref{main:even} & \texttt{BernsteinWalsh.fixed\_even\_rank}\\
Theorem~\ref{main:ten} & \texttt{Ten.normalized}, \texttt{Ten.law\_windable}, \texttt{Ten.law\_sos}\\
Theorem~\ref{main:grouped} & \texttt{Grouped.newton\_exclusion}, \texttt{Grouped.newton\_exclusion8}\\
Theorem~\ref{main:distance} & \texttt{error\_interval}, \texttt{repeated\_gap}\\
\bottomrule
\end{tabular}
\end{center}
The graph proofs start from matching sums. For the remaining assertions see \texttt{Ten.kernel\_pos},
\texttt{Grouped.Pattern.tv\_gap}, \texttt{Grouped.newton\_tv\_gap8} and
\texttt{explicit\_upper}. The supplement lists exact theorem statements
and commands for kernel replay. The optional finite
checks are not premises of the proofs. Literature comparisons and
historical attributions are outside the scope of the formal verification.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.

\def\bibliofont{\normalfont\normalsize}

\end{document}